\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Bernoulli}{Bernoulli}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Bin}{Bin}

\newcommand{\E}{\mathbb E}
\newcommand{\Pbb}{\mathbb P}

\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}

\title{Optimal Allocations for Gamma Completion\\and MDS Recovery}
\author{Christopher D. Long}
\date{1 December 2026}
\hypersetup{pdftitle={Optimal Allocations for Gamma Completion and MDS Recovery},pdfauthor={Christopher D. Long}}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We optimize the probability that at least \(k\) of \(n\) independent Gamma requirements finish by a prescribed deadline, subject to a fixed total allocation rate. For a common shape greater than one, every maximizing allocation is uniform on its positive support. We completely classify the resulting support phases for \(k\ge2\): two support curves either are strictly ordered at every positive budget or have a unique transverse crossing in favor of the larger support. A continuous interpolation is strictly log-concave in the logarithm of support size. Consequently the optimal supports form a consecutive staircase from the small-budget winner through full support, with no re-entry or skipped transition and exactly two adjacent supports at each phase boundary. The allocation proof combines pivotal probabilities, log-concavity of Bernoulli convolutions, and a mixed Gamma tail-ratio bound; the support proof uses cumulative-hazard geometry, exponential order statistics, and the Pr\'ekopa--Leindler inequality. Shapes below one have a unique full-uniform optimum. At shape one, the same holds for \(k\ge2\), while every allocation ties for \(k=1\). For shapes greater than one and \(k=1\), one active coordinate is optimal. Integer shapes give Poissonized MDS recovery. For fixed \(k\ge2\) and shape \(\tau>1\), the late crossing budgets grow as \((\tau-1)q^2\log q/(k-1)\), with an explicit second-order expansion. We classify the degenerate stability threshold and give sufficient conditions for other common recovery responses.
\end{abstract}

\section{Introduction}
A collection of types shares a fixed resource budget. Each type is recovered once its random requirement has been met, and success means that at least \(k\) types have recovered. Is it best to distribute the resource evenly, or to sacrifice some types and protect the rest more intensively? We determine both the form of the optimum and its complete support phases. For independent Gamma requirements with a common shape greater than one, every optimum has equal positive allocations and zero allocations elsewhere. We call this form \emph{active-uniform}.

For Poisson read counts, an integer Gamma shape \(t\) is equivalent to requiring at least \(t\) reads of each recovered type. The cardinality condition is the recovery rule of an outer \([n,k]\) MDS code. The theorem thus applies to the nonuniform coverage-depth problem in DNA storage, but its continuous-shape formulation is independent of that application. Theorem~\ref{thm:gamma-active-uniform} gives the full optimizer classification, including the different behavior at shapes at or below one.

The support phases have the following complete description. Here
\(F_\tau\) denotes the distribution function of a unit-rate Gamma
variable of shape \(\tau\).

\newpage
\begin{theorem}[Complete Gamma MDS support staircase]
\label{thm:mds-global-support-staircase}
Fix a real \(\tau>1\) and integers \(n\ge k\ge2\). Put
\begin{gather*}
 V_q(M)=\Pbb\bigl(\Bin(q,F_\tau(M/q))\ge k\bigr),\\
 c_{k,\tau}(q)=\frac{\binom qk}{q^{\tau k}},\qquad
 q_0=\max\operatorname*{arg\,max}_{k\le q\le n}c_{k,\tau}(q).
\end{gather*}
For each \(q_0\le q<n\), the curves \(V_q,V_{q+1}\) have a unique
crossing \(\beta_q>0\). If \(q_0<n\), these satisfy
\[
 0<\beta_{q_0}<\beta_{q_0+1}<\cdots<\beta_{n-1}<\infty.
\]
With \(\beta_{q_0-1}=0\) and \(\beta_n=\infty\), for every \(M>0\),
\[
 \operatorname*{arg\,max}_{k\le r\le n}V_r(M)=
 \begin{cases}
 \{q\},&\beta_{q-1}<M<\beta_q,\quad q_0\le q\le n,\\
 \{q,q+1\},&M=\beta_q,\quad q_0\le q<n.
 \end{cases}
\]
For independent \(B_i\sim\Bernoulli(F_\tau(\lambda_i))\), all
allocations maximizing \(\Pbb(\sum_{i=1}^n B_i\ge k)\) subject to
\(\lambda_i\ge0\) and \(\sum_{i=1}^n\lambda_i=M\) are exactly the
permutations of
\[
 (\underbrace{M/q,\ldots,M/q}_{q\text{ entries}},0,\ldots,0)
\]
for the support sizes in this set. Every support from \(q_0\) through
\(n\) is uniquely optimal on a nonempty open budget interval; supports
below \(q_0\) are never optimal. If \(q_0=n\), the crossing list is
empty and full uniformity is uniquely optimal for every \(M>0\).
\end{theorem}

The proof is in Section~\ref{sec:mds-global-support}. Thus no optimal
support can re-enter after losing optimality, and no transition after
\(q_0\) skips a support. The initial support itself can exceed \(k\):
for \(k=10,\tau=2,n\ge12\), one has \(q_0=12\)
(Example~\ref{ex:mds-small-depth-twelve}).

\paragraph{Proof and consequences.}
Conditioning on all but two Bernoulli recovery indicators produces a pair objective determined by two adjacent probabilities of the remaining sum. Its stationary equations and log-concavity restrict a nonuniform local maximum to one small coordinate and equal larger coordinates. A mixed Gamma tail-ratio inequality then gives a strictly positive second derivative in a feasible direction, excluding that last pattern. The argument is analytic for every real shape greater than one; it is not an extrapolation from computations at integer shapes.

Section~\ref{sec:mds-support} gives the endpoint support laws and the
local stability criterion. The global support proof in
Section~\ref{sec:mds-global-support} uses a different consequence of
the Gamma tail ratios: geometric concavity of the cumulative hazard.
Its inverse transfers a strict quantile comparison from exponential
order statistics, proving uniqueness and orientation of every
pairwise crossing. Exponential spacings and the Pr\'ekopa--Leindler
inequality give strict concavity in logarithmic support, which orders
the adjacent crossings and excludes skipped phases.
Section~\ref{subsec:common-recovery-criterion} isolates sufficient
hypotheses on a common recovery curve, and
Section~\ref{sec:perturbation} gives a perturbation bound for finite
comparisons.

\paragraph{Related work and scope.}
Nonuniform coupon collection and its links to caching were developed in \cite{FGT1992}. Equal non-null probabilities are stochastically optimal for collecting a prescribed number of distinct types \cite[arXiv v1, Theorems~2--3]{Anceaume2015}; this supplies the first-copy benchmark. For integer shapes and \(k=n\), full uniformity is also the singleton-package specialization of the Poissonized multiple-copy result in~\cite[Theorem~4.2]{LongPackages2026}. The DNA coverage study \cite[arXiv v3, Theorem~1]{BarLevSabaryGabrysYaakobi2025} states its uniform-allocation theorem for the first-copy case. Computational methods for collecting multiple copies of any prescribed number of types are given in \cite{Abraham2026}. Our companion paper \cite{LongCloud2026} treats the separable expected-defect objective and proves its exact support staircase. That is a different objective, and neither its optimizer nor its phase diagram automatically optimizes deadline success.

Dupraz et al.~\cite{Dupraz2026} optimize the rate split between inner and outer codes for average read cost. Gross et al.~\cite{Gross2026} optimize the choice of linear code for full-span recovery. We hold the recovery rule fixed and optimize the sampling law. Cao, Zhou and Chen~\cite{CaoZhouChen2026} estimate retrieval reliability for specified channel distributions. Cao and Kiah~\cite{CaoKiah2026} optimize a systematic/parity ratio for asymptotic mean random access to a specified information symbol. Here the target is a deadline for recovering any \(k\) types. At the minimum feasible fixed-read budget, the leading polynomial also occurs in Tur\'an graph inducibility; Corollary~\ref{cor:first-fixed-budget} gives the correspondence.

Equal-positive-coordinate extremizers also arise for weighted-exponential sum tails in the MISO outage theorem \cite{Abbe2013}; our objective is instead a Gamma order-statistic tail. Gamma order-statistic comparisons, including majorization results for shapes at most one \cite{SunZhang2004,SunZhang2005}, Mills-ratio inequalities \cite{Baricz2012}, and incomplete-Gamma bounds \cite{Segura2014} provide additional context. We use log-concavity of Bernoulli convolutions \cite{Liggett1997}, and prove the particular mixed tail-ratio estimate required here directly. The theorem concerns a common recovery response and an unweighted budget; heterogeneous requirements, fixed-read multinomial optimization beyond the first-copy case, and optimization of expected completion time require separate arguments.
\section{MDS success-probability optimization}
\label{sec:mds-success-modules}

MDS success depends on the entire distribution of the number of recovered types. Its maximum is nevertheless attained by an active-uniform allocation. We prove this assertion together with a complete description of the maximizing allocations, including the constant-objective exception. The argument applies to a common Gamma recovery curve of any positive shape; the Poisson threshold model is its integer-shape specialization.

For \(\tau>0\), define
\[
  g_\tau(x)=\frac{x^{\tau-1}e^{-x}}{\Gamma(\tau)},
  \qquad
  F_\tau(x)=\frac{1}{\Gamma(\tau)}
       \int_0^x s^{\tau-1}e^{-s}\,ds
  \quad(x>0),
\]
and set \(F_\tau(0)=0\).  Thus \(F_\tau\) is the distribution function of a unit-rate Gamma random variable with shape \(\tau\).  For every integer \(t\ge1\), integration by parts gives
\[
  F_t(x)=1-e^{-x}\sum_{j=0}^{t-1}\frac{x^j}{j!}
        =\phi_t(x).
\]
For a \(q\)-coordinate allocation, write
\[
  \mathcal S_{q,k,\tau}(\lambda_1,\ldots,\lambda_q)
  =\Pbb\left(\sum_{i=1}^q B_i\ge k\right),
  \qquad B_i\sim\Bernoulli(F_\tau(\lambda_i))
\]
with independent Bernoulli variables.  The constraint is
\(\lambda_i\ge0\), \(\sum_i\lambda_i=M\).  In particular, when \(\tau=t\) is an integer, this notation agrees with the Poissonized MDS success objective.

\begin{theorem}[Gamma active-uniform theorem]
\label{thm:gamma-active-uniform}
Fix \(n\ge1\), \(1\le k\le n\), \(\tau>0\), and \(M>0\).  Then
\[
  \max_{\lambda_i\ge0,\ \sum_{i=1}^n\lambda_i=M}
       \mathcal S_{n,k,\tau}(\lambda)
  =\max_{q=k,\ldots,n}
       \Pbb\left(\Bin(q,F_\tau(M/q))\ge k\right).
\]
The maximizing allocations are classified as follows.
\begin{enumerate}
\item If \(\tau>1\), every maximizer is uniform on its positive support.  More precisely, the complete set of maximizers consists of the permutations of
\[
  (\underbrace{M/q,\ldots,M/q}_{q\text{ coordinates}},0,\ldots,0)
\]
for support sizes \(q\) attaining the finite maximum above.
\item If \(0<\tau<1\), the unique maximizing vector is
\(\lambda_1=\cdots=\lambda_n=M/n\), for every \(k\).
\item If \(\tau=1\) and \(k\ge2\), the unique maximizing vector is again full uniformity.
\item If \(\tau=1\) and \(k=1\), every allocation has success probability \(1-e^{-M}\).
\end{enumerate}
For \(\tau>1\) and \(k=1\), the maximizing support has size one.  For \(k=n\), full uniformity is the unique maximizer for every \(\tau>0\).
\end{theorem}

\begin{theorem}[Poissonized active-uniform MDS success theorem]
\label{thm:full-mds-active-uniform}
Fix integers \(n\ge1\), \(1\le k\le n\), and \(t\ge1\), and let \(M>0\).  For independent
\(B_i\sim\Bernoulli(\phi_t(\lambda_i))\),
\[
  \boxed{
  \max_{\lambda_i\ge0,\ \sum_{i=1}^n\lambda_i=M}
       \Pbb\left(\sum_{i=1}^n B_i\ge k\right)
  =\max_{q=k,\ldots,n}
       \Pbb\left(\Bin(q,\phi_t(M/q))\ge k\right).
  }
\]
If \(t\ge2\), every maximizing allocation is active-uniform, and its support size attains the maximum on the right.  Conversely, every active-uniform allocation with such a support size is a maximizer.  If \(t=1\) and \(k\ge2\), full uniformity is the unique maximizer.  If \(t=k=1\), every allocation is a maximizer.
\end{theorem}

The Poissonized theorem follows from Theorem \ref{thm:gamma-active-uniform} by taking \(\tau=t\).  We prove the Gamma theorem below.  The proof uses pivotal probabilities to control the possible active levels and then excludes asymmetric local maxima by two feasible second variations.

\begin{remark}[Gamma completion times]
Let \(Y_1,\ldots,Y_n\) be independent unit-rate Gamma variables of common shape \(\tau\), and let \(p_i\ge0\), \(\sum_i p_i=1\).  Define \(T_i=Y_i/p_i\) when \(p_i>0\), and \(T_i=\infty\) otherwise.  For the \(k\)-th order statistic,
\[
  \Pbb(T_{(k)}\le M)=\mathcal S_{n,k,\tau}(Mp).
\]
Thus Theorem \ref{thm:gamma-active-uniform} also optimizes the probability of completing at least \(k\) independent Gamma requirements by a fixed deadline.  Integer shapes recover the Poisson threshold model.  Noninteger shapes describe a Gamma requirement rather than a fractional number of required reads.
\end{remark}

\subsection{Gamma tail-to-density ratios}

Fix \(\tau>0\), put \(m=\tau-1\), and temporarily write \(F=F_\tau\), \(g=g_\tau\).  Define
\[
  P(z)=\frac{1-F(z)}{g(z)},
  \qquad Q(z)=\frac{F(z)}{g(z)}.
\]
Changes of variables in the two Gamma integrals give, for every \(m>-1\),
\begin{align}
  P(z)&=\int_0^\infty e^{-u}
                  \left(1+\frac uz\right)^m\,du,
       \label{eq:mds-gamma-P-integral}\\
  Q(z)&=z\int_0^1 e^{zv}(1-v)^m\,dv.
       \label{eq:mds-gamma-Q-integral}
\end{align}
In particular, \(P,Q>0\) and \(Q',Q''>0\).  When \(m>0\), also \(P'<0\) and \(P''>0\), since
\[
  \frac{d^2}{dz^2}\left(1+\frac uz\right)^m
  =\frac{mu}{z^3}\left(1+\frac uz\right)^{m-2}
      \left(2+(m+1)\frac uz\right)>0
  \qquad(u>0).
\]
Differentiation under these integrals is justified locally on \(z>0\) by an integrable dominating function.

For \(m>0\), set
\[
  \eta(z)=-\frac{zP'(z)}{P(z)},
  \qquad
  \zeta(z)=\frac{zQ'(z)}{Q(z)}.
\]
Both functions are positive.  Since \(g'/g=m/z-1\),
\[
  zP'=(z-m)P-z,
  \qquad
  zQ'=(z-m)Q+z.
\]
Writing \(h=z-m+1\), differentiation yields
\begin{equation}
\label{eq:mds-gamma-riccati}
  z\eta'=\eta^2+h\eta-m,
  \qquad
  z\zeta'=-\zeta^2+h\zeta+m.
\end{equation}

\begin{lemma}[Mixed Gamma tail-ratio bound]
\label{lem:gamma-tail-ratio-bound}
Let \(\tau>1\), put \(m=\tau-1\), and let \(\eta,\zeta\) be the
corresponding Gamma tail-ratio elasticities defined above. Then, for
every \(z>0\),
\[
  \frac{3m}{5}<\eta(z)\zeta(z)<m.
\]
\end{lemma}

\begin{proof}
Put \(W=\eta\zeta\) and \(\Delta=\zeta-\eta\).  From \eqref{eq:mds-gamma-riccati},
\[
  zW'=2hW-(W+m)\Delta,
  \qquad
  z\Delta'=-\Delta^2-2W+h\Delta+2m.
\]
At a critical point of \(W\), the first identity gives
\(\Delta=2hW/(W+m)\).  Differentiating the first identity and substituting this expression into the second gives
\begin{equation}
\label{eq:mds-gamma-critical-second-derivative}
  \frac{z^2W''}{2W}
  =z-\left(\frac{m^2}{W}-W\right)
     -\frac{m-W}{m+W}(z-m+1)^2.
\end{equation}
If \(0<W\le3m/5\), then
\[
  \frac{m^2}{W}-W\ge\frac{16m}{15},
  \qquad
  \frac{m-W}{m+W}\ge\frac14.
\]
Consequently, at any critical point with \(W\le3m/5\),
\[
  \frac{z^2W''}{2W}
  \le z-\frac{16m}{15}-\frac{(z-m+1)^2}{4}
  =-\frac{(z-m-1)^2}{4}-\frac m{15}<0.
\]
On the other hand, the endpoint expansions of the Gamma integrals give
\[
  \eta(z)\longrightarrow m,
  \qquad \zeta(z)\longrightarrow1
  \quad(z\downarrow0),
\]
and
\[
  \eta(z)=\frac mz+O(z^{-2}),
  \qquad \zeta(z)=z-m+o(1)
  \quad(z\to\infty).
\]
For example, at zero one has
\(P(z)\sim\Gamma(m+1)z^{-m}\) and \(Q(z)\sim z/(m+1)\).
At infinity, Taylor expansion under the exponentially weighted integral
in~\eqref{eq:mds-gamma-P-integral} gives
\[
 P(z)=\int_0^\infty e^{-u}\left(1+\frac uz\right)^m\,du
     =1+\frac mz+O(z^{-2}).
\]
Consequently \(\eta=-zP'/P=m/z+O(z^{-2})\).  Also the identity
\(zQ'=(z-m)Q+z\) gives
\[
 \zeta=z-m+\frac z{Q(z)}=z-m+o(1),
\]
since \(Q(z)\to\infty\).  Thus \(W(z)\to m\) at both ends.  If \(W\) reached \(3m/5\) or a smaller value, it would attain an interior minimum at or below that level.  This contradicts \eqref{eq:mds-gamma-critical-second-derivative}, proving the lower bound.

For the upper bound, use the probability density on \((0,\infty)\) proportional to \(e^{-u}(1+u/z)^m\), and let \(V=u/(z+u)\).  Then
\begin{equation}\label{eq:mds-gamma-eta-decrease}
  \eta=m\E[V],
  \qquad
  z\eta'=-m\E[V(1-V)]-m^2\Var(V)<0.
\end{equation}
Under the probability density on \((0,1)\) proportional to \(e^{zv}(1-v)^m\), one similarly has
\[
  \zeta=1+z\E[v],
  \qquad
  \zeta'=\E[v]+z\Var(v)>0.
\]
Equation \eqref{eq:mds-gamma-riccati} therefore implies
\[
  h<\frac m\eta-\eta,
  \qquad
  h>\zeta-\frac m\zeta.
\]
Combining these inequalities gives
\(\eta+\zeta<m(1/\eta+1/\zeta)\), which is equivalent to \(\eta\zeta<m\).
\end{proof}

\begin{lemma}[Two slope monotonicities]
\label{lem:scaled-tail-auxiliary-monotonicity}
For \(\tau>1\), the functions
\[
  L_1(z)=\frac{-P'(z)}{Q'(z)},
  \qquad
  L_2(z)=\frac{(-P'(z))Q(z)^2}{Q'(z)P(z)^2}
\]
are respectively strictly decreasing and strictly increasing on \((0,\infty)\).
\end{lemma}

\begin{proof}
The signs \(P'<0,P''>0,Q'>0,Q''>0\) show that \(L_1\) is strictly decreasing.  Also
\[
  L_2=\frac{\eta}{\zeta}\frac QP.
\]
Using \eqref{eq:mds-gamma-riccati} and Lemma \ref{lem:gamma-tail-ratio-bound},
\[
  z\frac{d}{dz}\log L_2
  =(\eta+\zeta)\left(2-\frac m{\eta\zeta}\right)
  >\frac{\eta+\zeta}{3}>0.
\]
This proves the second assertion.
\end{proof}

\subsection{Endpoint faces and pivotal probabilities}

\begin{lemma}[Endpoint cases]
\label{lem:mds-endpoint-cases}
On the closed \(q\)-coordinate simplex with total mass \(M>0\), the following statements hold.
\begin{enumerate}
\item For \(\tau>1\) and \(k=1\), the maximizers are exactly the one-point allocations \((M,0,\ldots,0)\) and their permutations.
\item For every \(\tau>0\) and \(k=q\), the unique maximizer is the barycenter \(\lambda_i=M/q\).
\end{enumerate}
\end{lemma}

\begin{proof}
If \(\tau>1\), \(P\) is strictly decreasing, so the hazard \(g/(1-F)=1/P\) is strictly increasing.  Since \(F(0)=0\), integration of the hazard gives, for \(x,y>0\),
\[
  1-F(x+y)<(1-F(x))(1-F(y)).
\]
Indeed, the integral of the hazard on \([x,x+y]\) is strictly larger than its integral on \([0,y]\).  Iterating the inequality shows that
\[
  \mathcal S_{q,1,\tau}(\lambda)
  =1-\prod_i(1-F(\lambda_i))\le F(M),
\]
with equality exactly when only one coordinate is positive.

For \(k=q\), the objective is \(\prod_iF(\lambda_i)\).  Formula \eqref{eq:mds-gamma-Q-integral} gives \(Q'>0\) for every \(\tau>0\), so
\[
  (\log F)'=\frac gF=\frac1Q
\]
is strictly decreasing.  Strict Jensen's inequality therefore gives
\[
  \prod_{i=1}^qF(\lambda_i)\le F(M/q)^q,
\]
with equality only at the barycenter.  Boundary allocations have zero product, whereas the barycenter has positive product.
\end{proof}

\begin{lemma}[Support-shadow KKT equations]
\label{lem:support-shadow-kkt-general}
Let \(\tau>0\), \(1\le k\le q\), and \(\lambda_i>0\).  Set
\[
  R_i(\lambda)=\Pbb\left(\sum_{j\ne i}B_j=k-1\right).
\]
Then
\[
  \frac{\partial\mathcal S_{q,k,\tau}}{\partial\lambda_i}
  =g_\tau(\lambda_i)R_i(\lambda)>0.
\]
At an interior stationary point under \(\sum_i\lambda_i=M\), these derivatives are equal for all active coordinates.
\end{lemma}

\begin{proof}
Write \(\theta_i=F_\tau(\lambda_i)\) and \(Z_{-i}=\sum_{j\ne i}B_j\).  Conditioning on \(B_i\),
\[
  \mathcal S_{q,k,\tau}
  =\theta_i\Pbb(Z_{-i}\ge k-1)
    +(1-\theta_i)\Pbb(Z_{-i}\ge k).
\]
Hence \(\partial\mathcal S/\partial\theta_i=\Pbb(Z_{-i}=k-1)\).  The chain rule gives the asserted derivative.  Every active Bernoulli parameter lies in \((0,1)\), so the pivotal probability is positive.  The equality at a constrained stationary point is the Lagrange multiplier equation.
\end{proof}

\begin{lemma}[Pair-shadow reduction]
\label{lem:pair-shadow-reduction}
Let \(q\ge3\), \(2\le k\le q-1\), and \(\tau>0\), and work on a positive \(q\)-coordinate face.  For distinct \(i,j\), define
\[
  Z_{ij}=\sum_{\ell\ne i,j}B_\ell,
  \quad
  \beta_{ij}=\Pbb(Z_{ij}=k-1),
  \quad
  \gamma_{ij}=\Pbb(Z_{ij}=k-2),
  \quad
  \alpha_{ij}=1-\frac{\gamma_{ij}}{\beta_{ij}}.
\]
Then \(\beta_{ij},\gamma_{ij}>0\) and \(\alpha_{ij}<1\).  With all other coordinates fixed, the pair contribution to the objective, up to an additive constant, is
\[
  \beta_{ij}\bigl(F_\tau(\lambda_i)+F_\tau(\lambda_j)
                -\alpha_{ij}F_\tau(\lambda_i)F_\tau(\lambda_j)\bigr).
\]
At an interior stationary point,
\[
  L_{\alpha_{ij}}(\lambda_i)=L_{\alpha_{ij}}(\lambda_j),
  \qquad
  L_\alpha(x)=\frac{g_\tau(x)}{1-\alpha F_\tau(x)}.
\]
\end{lemma}

\begin{proof}
The shadow \(Z_{ij}\) assigns positive probability to every integer from \(0\) through \(q-2\), proving the positivity assertions.  If \(Z_{ij}\ge k\), the pair does not affect success; if \(Z_{ij}\le k-3\), the pair cannot produce success.  When \(Z_{ij}=k-1\), at least one of the pair must succeed, and when \(Z_{ij}=k-2\), both must succeed.  Writing \(\theta_h=F_\tau(\lambda_h)\), the nonconstant contribution is therefore
\[
  \beta_{ij}(\theta_i+\theta_j-\theta_i\theta_j)
  +\gamma_{ij}\theta_i\theta_j,
\]
which is the claimed expression.  The two active partial derivatives are
\[
  \beta_{ij}g_\tau(\lambda_i)(1-\alpha_{ij}\theta_j),
  \qquad
  \beta_{ij}g_\tau(\lambda_j)(1-\alpha_{ij}\theta_i).
\]
Their equality is equivalent to the marginal-ratio equation, since
\(1-\alpha_{ij}\theta_h>0\).
\end{proof}

\subsection{Marginal-ratio and shadow monotonicity}

\begin{lemma}[Marginal-ratio shape]
\label{lem:general-marginal-ratio-shape}
Let \(\tau>1\), put \(m=\tau-1\), and fix \(\alpha<1\).  Then
\[
  L_\alpha(x)=\frac{g_\tau(x)}{1-\alpha F_\tau(x)}
\]
is strictly unimodal on \((0,\infty)\).  Its unique maximizer \(x_*(\alpha)\) is strictly increasing in \(\alpha\), and
\[
  x_*(\alpha)<m\quad(\alpha<0),\qquad
  x_*(0)=m,\qquad
  x_*(\alpha)>m\quad(0<\alpha<1).
\]
\end{lemma}

\begin{proof}
Write \(g=g_\tau\), \(F=F_\tau\), \(u=g'/g=m/x-1\), and \(D=1-\alpha F>0\).  The derivative of \(L_\alpha\) has the sign of
\[
  N_\alpha=uD+\alpha g.
\]
The terms involving \(g'\) cancel when this expression is differentiated:
\[
  N_\alpha'=u'D=-\frac m{x^2}D<0.
\]
Moreover, \(N_\alpha(0+)=+\infty\) and
\(N_\alpha(\infty)=-(1-\alpha)<0\).  Thus there is exactly one zero, with \(L_\alpha\) strictly increasing before it and strictly decreasing after it.

At the zero of \(N_\alpha\), the critical relation
\(uD+\alpha g=0\) gives
\[
  \partial_\alpha N_\alpha=g-uF=\frac gD>0.
\]
Since \(N_\alpha'<0\), implicit differentiation shows that \(x_*(\alpha)\) is strictly increasing.  Finally, \(N_\alpha(m)=\alpha g(m)\), giving the stated comparison with \(m\).
\end{proof}

\begin{lemma}[Pair-shadow monotonicity]
\label{lem:pair-shadow-monotonicity}
Let \(W\) be a Poisson-binomial random variable with masses \(p_j\), extended by zero outside its support.  For \(0<\theta<1\), put
\[
  \beta(\theta)=(1-\theta)p_{k-1}+\theta p_{k-2},
  \qquad
  \gamma(\theta)=(1-\theta)p_{k-2}+\theta p_{k-3}.
\]
Wherever \(\beta(\theta)>0\), the function
\(\alpha(\theta)=1-\gamma(\theta)/\beta(\theta)\)
is nondecreasing.
\end{lemma}

\begin{proof}
Direct differentiation gives
\[
  \alpha'(\theta)
  =\frac{p_{k-2}^2-p_{k-1}p_{k-3}}{\beta(\theta)^2}\ge0.
\]
The last inequality is log-concavity of the Poisson-binomial mass
sequence.  If \(W\) is a sum of \(d\) Bernoulli variables, its
probability generating polynomial is a product of linear factors with
nonpositive real zeros.  For an interior index \(j\), Newton's
inequalities give the normalized form
\[
 \left(\frac{p_j}{\binom dj}\right)^2
 \ge
 \frac{p_{j-1}}{\binom d{j-1}}
 \frac{p_{j+1}}{\binom d{j+1}}.
\]
Since \(\binom dj^2>\binom d{j-1}\binom d{j+1}\), this implies
\(p_j^2\ge p_{j-1}p_{j+1}\).  Taking \(j=k-2\) proves the displayed
inequality; boundary indices follow from the zero extension.  See also
\cite{Liggett1997}.
\end{proof}

\subsection{Exclusion of asymmetric critical patterns}

Throughout this subsection, assume \(\tau>1\) and \(2\le k\le q-1\).

\begin{proposition}[No three active levels]
\label{prop:no-three-active-levels}
At an interior stationary point of \(\mathcal S_{q,k,\tau}\), the active coordinates take at most two distinct values.
\end{proposition}

\begin{proof}
Suppose that three coordinates satisfy \(x_1<x_2<x_3\).  For the pairs \(12\) and \(23\), Lemmas \ref{lem:pair-shadow-reduction} and \ref{lem:general-marginal-ratio-shape} imply
\[
  x_1<x_*(\alpha_{12})<x_2
  <x_*(\alpha_{23})<x_3.
\]
After removing these three coordinates, let the remaining Bernoulli sum be \(W\).  The \(12\)-shadow is \(W+B_3\), whereas the \(23\)-shadow is \(W+B_1\).  Since \(F_\tau(x_3)>F_\tau(x_1)\), Lemma \ref{lem:pair-shadow-monotonicity} gives
\(\alpha_{12}\ge\alpha_{23}\).  The increasing peak location then gives
\(x_*(\alpha_{12})\ge x_*(\alpha_{23})\), a contradiction.
\end{proof}

\begin{proposition}[Two-level local maxima are one-small]
\label{prop:two-level-one-small}
If an interior local maximum has two distinct active values \(x<y\), then the smaller value occurs exactly once.
\end{proposition}

\begin{proof}
For a pair consisting of one small and one large coordinate, the stationary equation gives
\(L_{\alpha_{xy}}(x)=L_{\alpha_{xy}}(y)\), so
\[
  x<x_*(\alpha_{xy})<y.
\]
Suppose that two small coordinates exist.  The shadow of an \(xx\)-pair is obtained from the shadow of an \(xy\)-pair by replacing one small Bernoulli parameter by a large one.  Hence
\[
  \alpha_{xx}\ge\alpha_{xy},
  \qquad x_*(\alpha_{xx})\ge x_*(\alpha_{xy})>x,
\]
and therefore \(L_{\alpha_{xx}}'(x)>0\).

Split the two small coordinates into \(x+\varepsilon,x-\varepsilon\), holding all others fixed.  This is a feasible variation for \(|\varepsilon|<x\).  By the pair-shadow formula, its second derivative at zero is
\[
  2\beta_{xx}\bigl[
       g_\tau'(x)(1-\alpha_{xx}F_\tau(x))
       +\alpha_{xx}g_\tau(x)^2\bigr].
\]
The bracket equals
\((1-\alpha_{xx}F_\tau(x))^2L_{\alpha_{xx}}'(x)>0\).
The feasible variation thus increases the objective to second order, contradicting local maximality.
\end{proof}

\begin{lemma}[One-small critical equation]
\label{lem:one-small-critical-equation}
At a point \((x,y,\ldots,y)\) with \(0<x<y\), set
\[
  c=q-1,\qquad
  a=\frac{q-k}{q-1},\qquad
  b=\frac{k-1}{q-1},
\]
and let \(D_x,D_y\) be the partial derivatives with respect to the small coordinate and one large coordinate.  Then
\[
  \frac{D_y}{D_x}
  =a\frac{P(x)}{P(y)}+b\frac{Q(x)}{Q(y)}.
\]
In particular, the stationary equation is \(K(x,y)=0\), where
\[
  K(x,y)=a\frac{P(x)}{P(y)}+b\frac{Q(x)}{Q(y)}-1.
\]
\end{lemma}

\begin{proof}
Write \(\theta_x=F_\tau(x)\), \(\theta_y=F_\tau(y)\).  The two pivotal probabilities are
\[
  R_x=\Pbb(\Bin(c,\theta_y)=k-1)
\]
and
\[
  R_y=(1-\theta_x)\Pbb(\Bin(c-1,\theta_y)=k-1)
      +\theta_x\Pbb(\Bin(c-1,\theta_y)=k-2).
\]
The binomial coefficient ratios give
\[
  \frac{R_y}{R_x}
  =a\frac{1-\theta_x}{1-\theta_y}
    +b\frac{\theta_x}{\theta_y}.
\]
Since \(D_x=g_\tau(x)R_x\), \(D_y=g_\tau(y)R_y\), and
\(P=(1-F_\tau)/g_\tau\), \(Q=F_\tau/g_\tau\), multiplication by \(g_\tau(y)/g_\tau(x)\) gives the asserted identity.
\end{proof}

\begin{proposition}[No asymmetric one-small local maximum]
\label{prop:no-one-small-local-max}
An asymmetric one-small stationary point is a strict local minimum along the feasible path on which its large coordinates remain equal.  In particular, it cannot be an interior local maximum of \(\mathcal S_{q,k,\tau}\).
\end{proposition}

\begin{proof}
Use the notation of Lemma \ref{lem:one-small-critical-equation}.  At the stationary point, put
\[
  U=\frac{P(x)}{P(y)}>1,
  \qquad
  V=\frac{Q(x)}{Q(y)}<1,
  \qquad
  S=\frac{P(x)-P(y)}{Q(y)-Q(x)}.
\]
The equation \(aU+bV=1\), together with \(a+b=1\), is equivalent to
\[
  \frac ba=\frac{U-1}{1-V}
          =S\frac{Q(y)}{P(y)}.
\]
Cauchy's mean-value theorem and the strict decrease of \(L_1\) in Lemma \ref{lem:scaled-tail-auxiliary-monotonicity} give
\[
  S=L_1(\xi)<L_1(x)
  \qquad\text{for some }\xi\in(x,y).
\]
Applying the same theorem to \(1/P\) and \(-1/Q\), and using the strict increase of \(L_2\), gives
\[
  S\frac{Q(x)Q(y)}{P(x)P(y)}
  =L_2(\widetilde\xi)<L_2(y)
  \qquad\text{for some }\widetilde\xi\in(x,y).
\]
After substitution of \(b/a\), these inequalities become
\[
  aU\eta(x)>bV\zeta(x),
  \qquad
  aU\eta(y)>bV\zeta(y).
\]
Thus the partial derivatives of \(K\), with \(x,y\) regarded as independent variables, satisfy
\[
  K_x=\frac{-aU\eta(x)+bV\zeta(x)}x<0,
  \qquad
  K_y=\frac{aU\eta(y)-bV\zeta(y)}y>0.
\]
Along the fixed-mass path \(y=(M-x)/c\), define
\(G(x)=\mathcal S_{q,k,\tau}(x,y,\ldots,y)\).  There are \(c\) large coordinates, so
\[
  G'=D_x-D_y=-D_xK.
\]
At the stationary point \(K=0\), and hence
\[
  G''=-D_x\left(K_x-\frac1cK_y\right)>0.
\]
This proves the asserted strict local minimum along the path and excludes an interior local maximum on the face.
\end{proof}

\subsection{Completion of the proof and shapes at or below one}

\begin{proof}[Proof of Theorem \ref{thm:gamma-active-uniform}]
The objective is continuous on the compact allocation simplex, so it attains its maximum.  A maximizing allocation has at least \(k\) positive coordinates: a smaller support has success probability zero, whereas the uniform allocation on \(k\) coordinates has positive success probability.

First suppose \(\tau>1\), and let \(q\ge k\) be the positive support size of a maximizer.  The point is an interior local maximum on that face.  The endpoint cases \(k=1\) and \(k=q\) are covered by Lemma \ref{lem:mds-endpoint-cases}.  For \(2\le k\le q-1\), Proposition \ref{prop:no-three-active-levels} allows at most two active values.  If two values occur, Proposition \ref{prop:two-level-one-small} forces a one-small configuration, which Proposition \ref{prop:no-one-small-local-max} excludes.  Therefore all positive coordinates are equal to \(M/q\).

Every active-uniform allocation on \(q\) coordinates has value
\[
  \Pbb\left(\Bin(q,F_\tau(M/q))\ge k\right),
\]
because its zero coordinates never recover.  Taking the maximum over \(q=k,\ldots,n\) proves the formula and the complete equality classification for \(\tau>1\).  The endpoint lemma also gives the asserted one-point optimum for \(k=1\).

Now suppose \(0<\tau<1\), so \(-1<m<0\).  Formula \eqref{eq:mds-gamma-P-integral} gives \(P'>0\), while \(g'<0\).  Consequently,
\[
  g'(1-F)+g^2<0,
\]
since the hazard \(g/(1-F)=1/P\) is strictly decreasing.  For \(\alpha<1\),
\[
  L_\alpha'
  =\frac{g'(1-\alpha F)+\alpha g^2}{(1-\alpha F)^2}<0.
\]
For \(\alpha\le0\), both terms in the numerator have the required sign.  For \(0<\alpha<1\), write that numerator as
\[
  (1-\alpha)g'+\alpha\bigl(g'(1-F)+g^2\bigr)<0.
\]
The derivative is also strictly negative at \(\alpha=1\).

Thus, when \(2\le k\le q-1\), the pair-shadow stationary equations force all active coordinates to be equal.  For \(k=1\), the objective is \(1-\prod_i(1-F(\lambda_i))\); equality of its active derivatives is equality of the strictly decreasing hazards \(g(\lambda_i)/(1-F(\lambda_i))\), which again forces equal coordinates.  The case \(k=q\) is already covered by Lemma \ref{lem:mds-endpoint-cases}.

No boundary allocation can maximize in this range of shapes.  Indeed, a boundary allocation with positive success has a positive support of size \(q\ge k\).  Activate a zero coordinate with mass \(\varepsilon\) and subtract this mass from one positive coordinate.  Its new recovery probability is
\[
  F_\tau(\varepsilon)
  =\frac{\varepsilon^\tau}{\Gamma(\tau+1)}(1+O(\varepsilon)).
\]
Let
\[
 R_{\rm new}=\Pbb\left(\text{exactly \(k-1\) of the original active
 coordinates recover}\right)>0.
\]
Multi-affinity of the Bernoulli tail in its success probabilities, and
differentiability of the donor response at its positive intensity, give
\[
 \mathcal S(\lambda(\varepsilon))-\mathcal S(\lambda(0))
 =\frac{R_{\rm new}}{\Gamma(\tau+1)}\varepsilon^\tau+O(\varepsilon).
\]
Because \(0<\tau<1\), one has \(O(\varepsilon)=o(\varepsilon^\tau)\),
so the displayed difference is positive for all sufficiently small
\(\varepsilon>0\).  Every maximizer therefore has full support, and the
preceding stationary-point argument proves that full uniformity is the
unique maximizer.

Finally, let \(\tau=1\).  For \(k=1\),
\[
  \mathcal S_{n,1,1}(\lambda)
  =1-\prod_i e^{-\lambda_i}=1-e^{-M},
\]
so every allocation is optimal.  Suppose \(k\ge2\).  For every \(\alpha<1\),
\[
  L_\alpha(x)=\frac{e^{-x}}{1-\alpha+\alpha e^{-x}},
  \qquad
  L_\alpha'(x)
  =-\frac{(1-\alpha)e^{-x}}
          {(1-\alpha+\alpha e^{-x})^2}<0.
\]
The pair-shadow equations, together with the \(k=q\) endpoint, show that any maximizing positive face must be uniform.  If such a face has \(q<n\) coordinates, put \(p=1-e^{-M/q}\).  On activating one zero coordinate and taking the mass from one positive coordinate, the new-coordinate derivative and donor derivative are respectively
\[
  \Pbb(\Bin(q,p)=k-1),
  \qquad
  (1-p)\Pbb(\Bin(q-1,p)=k-1).
\]
Their ratio is
\[
  \frac{\binom q{k-1}}{\binom{q-1}{k-1}}
  =\frac q{q-k+1}>1.
\]
Thus the first directional derivative along the activation path is the
positive donor derivative multiplied by
\(q/(q-k+1)-1\), and is strictly positive.  The perturbation strictly
improves the objective.  Hence a maximizer has full support and is
uniquely uniform.

In the cases \(0<\tau\le1\), the established full-uniform optimum is one of the active-uniform candidates, so it also proves the finite-maximum formula.  For \(k=n\), uniqueness for every \(\tau>0\) follows directly from Lemma \ref{lem:mds-endpoint-cases}.  This completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:full-mds-active-uniform}]
Apply Theorem \ref{thm:gamma-active-uniform} with \(\tau=t\), using \(F_t=\phi_t\).
\end{proof}

\begin{theorem}[Facewise active-uniform maximum]
\label{thm:facewise-active-uniform-maximum}
For \(M>0\), \(\tau>0\), and \(1\le k\le q\),
\[
  \max_{\lambda_i\ge0,\ \sum_{i=1}^q\lambda_i=M}
       \mathcal S_{q,k,\tau}(\lambda)
  =\max_{r=k,\ldots,q}
       \Pbb\left(\Bin(r,F_\tau(M/r))\ge k\right).
\]
The maximizing allocations have exactly the classification in Theorem \ref{thm:gamma-active-uniform}, with \(n=q\).
\end{theorem}

\begin{proof}
Apply Theorem \ref{thm:gamma-active-uniform} with \(n=q\), deleting any coordinates fixed to zero outside the face.
\end{proof}

\begin{remark}[Comparison with terminal-cloud minimization]
The expected-cloud theorem in \cite{LongCloud2026} and Theorem \ref{thm:full-mds-active-uniform} have the same active-uniform form but optimize different objectives.  For the expected terminal cloud at an integer threshold \(t\ge1\), the support size minimizes
\[
  (n-q)+q\bigl(1-F_t(M/q)\bigr).
\]
For MDS success, it maximizes
\[
  \Pbb\left(\Bin(q,\phi_t(M/q))\ge k\right).
\]
These support sizes need not agree. The expected-cloud support size
has an exact staircase \cite{LongCloud2026};
Theorem~\ref{thm:mds-global-support-staircase} proves the MDS staircase
by a separate comparison of binomial-tail probabilities. Neither
staircase follows from the other objective's optimizer classification.
\end{remark}

\section{Support selection and local stability}
\label{sec:mds-support}

Theorem~\ref{thm:gamma-active-uniform} reduces the allocation problem to
the finite family
\begin{equation}\label{eq:mds-support-values}
  V_q(M)=\Pbb\bigl(\Bin(q,F_\tau(M/q))\ge k\bigr),
  \qquad k\le q\le n.
\end{equation}
The support selected by this binomial tail can differ from the support
that minimizes the expected terminal cloud. We first give its small-
and large-depth limits and a local test that eliminates unstable
candidates. Section~\ref{sec:mds-global-support} then proves all global
crossings and the complete support staircase.
Throughout the asymptotic statements, \(n,k,\tau\) are fixed.

\subsection{Small-depth support selection}

\begin{proposition}[Small-depth expansion and tie-breaking]
\label{prop:mds-small-depth}
Let \(n\ge k\ge1\) and \(\tau>1\).  Uniformly over the finite set
\(q\in\{k,\ldots,n\}\), as \(M\downarrow0\),
\begin{equation}\label{eq:mds-small-depth}
  V_q(M)
  =\frac{\binom qk}{\Gamma(\tau+1)^kq^{\tau k}}M^{\tau k}
   \left[
     1-\frac{\tau k}{(\tau+1)q}M
     +O\bigl(M^{\min\{2,\tau\}}\bigr)
   \right].
\end{equation}
Put
\begin{equation}\label{eq:mds-leading-coefficient}
  c_{k,\tau}(q)=\frac{\binom qk}{q^{\tau k}},
  \qquad
  q_0=\max\operatorname*{arg\,max}_{k\le q\le n}c_{k,\tau}(q).
\end{equation}
There exists \(M_0>0\) such that \(q_0\) is the unique maximizing
support size in~\eqref{eq:mds-support-values} whenever \(0<M<M_0\).
Thus a tie between leading coefficients is resolved in favor of the
larger support.
\end{proposition}

\begin{proof}
Expanding the exponential in the defining Gamma integral gives
\[
  F_\tau(z)
  =\frac{z^\tau}{\Gamma(\tau+1)}
    \left[1-\frac{\tau}{\tau+1}z+O(z^2)\right].
\]
For fixed \(q\ge k\), the binomial tail at a small success probability
\(p\) satisfies
\[
  \Pbb(\Bin(q,p)\ge k)=\binom qk p^k\bigl(1+O(p)\bigr).
\]
Substitute \(p=F_\tau(M/q)\).  The linear correction comes from
\(F_\tau(M/q)^k\); the remaining relative errors have orders
\(M^2\) and \(M^\tau\).  This proves~\eqref{eq:mds-small-depth},
and finiteness of the set of supports makes the error uniform in \(q\).

Any support with a smaller leading coefficient is eventually inferior
to every support attaining the largest coefficient.  If two such
coefficients tie and \(q_1<q_2\), then the linear terms in
\eqref{eq:mds-small-depth} give
\[
  V_{q_2}(M)-V_{q_1}(M)
  =\frac{c_{k,\tau}(q_1)}{\Gamma(\tau+1)^k}
    \frac{\tau k}{\tau+1}
    \left(\frac1{q_1}-\frac1{q_2}\right)M^{\tau k+1}
    +o(M^{\tau k+1})>0
\]
for sufficiently small \(M>0\).  Here
\(\min\{2,\tau\}>1\) is essential.  A final minimum over the
finitely many comparison intervals proves the assertion.
\end{proof}

\begin{proposition}[Continuous localization of the leading support]
\label{prop:mds-leading-localization}
Let \(\tau>1\).  If \(k=1\), the coefficient
\(c_{1,\tau}(q)=q^{1-\tau}\) is strictly decreasing, so \(q_0=1\).
For \(k\ge2\), write
\[
  H_k=\sum_{j=1}^k\frac1j,
  \qquad
  \binom{x}{k}=\frac1{k!}\prod_{j=0}^{k-1}(x-j),\quad x\ge k.
\]
If \(H_k\le\tau\), the unique leading-coefficient maximizer is
\(q_0=k\).  If \(H_k>\tau\), there is a unique \(x_{k,\tau}>k\)
satisfying
\begin{equation}\label{eq:mds-leading-critical}
  \sum_{j=0}^{k-1}\frac{x_{k,\tau}}{x_{k,\tau}-j}=\tau k.
\end{equation}
Every integer maximizer of \(c_{k,\tau}\) lies in
\begin{equation}\label{eq:mds-leading-neighbors}
  \left\{
    \kappa_{k,n}\bigl(\lfloor x_{k,\tau}\rfloor\bigr),
    \kappa_{k,n}\bigl(\lceil x_{k,\tau}\rceil\bigr)
  \right\},
  \qquad
  \kappa_{k,n}(r)=\min\{n,\max\{k,r\}\}.
\end{equation}
\end{proposition}

\begin{proof}
For real \(x\ge k\),
\begin{equation}\label{eq:mds-leading-log-derivative}
  \frac{d}{d\log x}\log c_{k,\tau}(x)
  =D_{k,\tau}(x)
  :=\sum_{j=0}^{k-1}\frac{x}{x-j}-\tau k.
\end{equation}
For \(k\ge2\),
\[
  D_{k,\tau}'(x)
  =-\sum_{j=1}^{k-1}\frac{j}{(x-j)^2}<0,
  \qquad
  D_{k,\tau}(k)=k(H_k-\tau),
  \qquad
  \lim_{x\to\infty}D_{k,\tau}(x)=k(1-\tau)<0.
\]
These facts give the asserted monotonicity or the unique continuous
maximum.  A function that increases up to one point and decreases
afterward attains its maximum on an integer interval at one of the two
integers adjacent to that point, with the indicated endpoint clipping.
\end{proof}

\begin{example}[The small-depth support can exceed the decoding threshold]
\label{ex:mds-small-depth-twelve}
Take \(k=10\), \(\tau=2\), and any fixed \(n\ge12\).  Exact evaluation
of~\eqref{eq:mds-leading-log-derivative} gives
\[
  D_{10,2}(11)=\frac{5591}{2520}>0,
  \qquad
  D_{10,2}(12)=-\frac{1759}{2310}<0.
\]
The only possible integer leading-coefficient maximizers are therefore
\(11\) and \(12\).  Their exact ratio is
\[
  \frac{c_{10,2}(12)}{c_{10,2}(11)}
  =6\left(\frac{11}{12}\right)^{20}>1,
\]
where the last inequality is the integer comparison
\(6\cdot11^{20}>12^{20}\).  Consequently the unique optimal support
is \(q=12\) for all sufficiently small positive \(M\).  Relative to
using only \(k=10\) coordinates, its leading coefficient is larger by
the factor
\[
  \frac{c_{10,2}(12)}{c_{10,2}(10)}
  =66\left(\frac56\right)^{20}>1.
\]
Thus the possibility of sacrificing coordinates does not imply that
the smallest feasible support is optimal at small depth.
\end{example}

\subsection{Large-depth support selection}

\begin{proposition}[Eventual full support]
\label{prop:mds-large-depth}
Let \(\tau>0\), \(n\ge k\ge1\), and \(k\le q\le n\).  Put
\(r=q-k+1\).  As \(M\to\infty\),
\begin{equation}\label{eq:mds-large-depth}
  1-V_q(M)
  \sim
  \binom q{k-1}
  \frac{(M/q)^{(\tau-1)r}}{\Gamma(\tau)^r}
  e^{-rM/q}.
\end{equation}
If \(k\ge2\), there is \(M_1<\infty\) such that \(q=n\) is the
unique maximizing support size for every \(M>M_1\).  In that range
the unique maximizing allocation is \(\lambda_i=M/n\).
\end{proposition}

\begin{proof}
The upper Gamma tail satisfies
\[
  1-F_\tau(z)\sim\frac{z^{\tau-1}e^{-z}}{\Gamma(\tau)}.
\]
For completeness, this follows by applying l'H\^opital's rule to
\(\int_z^\infty s^{\tau-1}e^{-s}\,ds\) divided by
\(z^{\tau-1}e^{-z}\); the ratio of their derivatives tends to one.
Let \(u=1-F_\tau(M/q)\).  Failure on a \(q\)-point support means at
least \(r\) unsuccessful coordinates, and hence
\[
  1-V_q(M)=\Pbb(\Bin(q,u)\ge r)
  \sim\binom qr u^r.
\]
This proves~\eqref{eq:mds-large-depth} because
\(\binom qr=\binom q{k-1}\).

For \(k\ge2\), the exponential decay rate of failure,
\[
  \frac rq=1-\frac{k-1}{q},
\]
strictly increases with \(q\).  The failure probability at \(q=n\)
is therefore smaller than that at every \(q<n\) for sufficiently
large \(M\), regardless of the fixed polynomial factors in
\eqref{eq:mds-large-depth}.  There are only finitely many supports.
The allocation statement now follows from
Theorem~\ref{thm:gamma-active-uniform}.
\end{proof}

The restriction \(k\ge2\) in the support conclusion matters.  For
\(k=1\), Theorem~\ref{thm:gamma-active-uniform} gives one active
coordinate when \(\tau>1\), full uniformity when \(0<\tau<1\), and
the allocation-independent value \(1-e^{-M}\) when \(\tau=1\).

\subsection{The constrained Hessian at an active barycenter}

For \(\tau>1\), set \(m=\tau-1\) and define
\begin{equation}\label{eq:mds-stability-elasticities}
  \eta_\tau(z)=m-z+\frac{z g_\tau(z)}{1-F_\tau(z)},
  \qquad
  \zeta_\tau(z)=z-m+\frac{z g_\tau(z)}{F_\tau(z)}.
\end{equation}
These are the logarithmic derivatives
\(-zP'(z)/P(z)\) and \(zQ'(z)/Q(z)\) of the Gamma tail-to-density
ratios in Section~\ref{sec:mds-success-modules}.  The proof there gives
\[
  \eta_\tau\ \text{strictly decreasing from }m\text{ to }0,
  \qquad
  \zeta_\tau\ \text{strictly increasing from }1\text{ to }\infty.
\]

\begin{proposition}[Barycenter stability and its threshold]
\label{prop:mds-barycenter-stability}
Let \(\tau>1\) and \(2\le k\le q-1\).  At the barycenter of a
positive \(q\)-face, write
\[
  z=M/q,\qquad p=F_\tau(z),\qquad
  R=\Pbb(\Bin(q-1,p)=k-1),
  \qquad
  a=\frac{q-k}{q-1},\quad b=\frac{k-1}{q-1}.
\]
For every vector \(v\in\R^q\) with \(\sum_i v_i=0\),
\begin{equation}\label{eq:mds-barycenter-hessian}
  D^2\mathcal S_{q,k,\tau}(z,\ldots,z)[v,v]
  =\frac{g_\tau(z)R}{z}
    \bigl[a\eta_\tau(z)-b\zeta_\tau(z)\bigr]
    \sum_{i=1}^q v_i^2.
\end{equation}
Consequently:
\begin{enumerate}[label=(\roman*)]
  \item If \((\tau-1)(q-k)\le k-1\), this barycenter is a strict
  facewise local maximum for every \(M>0\).
  \item If \((\tau-1)(q-k)>k-1\), there is a unique \(z_*>0\)
  satisfying
  \begin{equation}\label{eq:mds-stability-threshold}
    (q-k)\eta_\tau(z_*)=(k-1)\zeta_\tau(z_*).
  \end{equation}
  The barycenter is a strict facewise local minimum for \(M<qz_*\)
  and a strict facewise local maximum for \(M>qz_*\).
\end{enumerate}
In particular, a candidate with
\((q-k)\eta_\tau(M/q)>(k-1)\zeta_\tau(M/q)\) cannot maximize
the full allocation problem.
\end{proposition}

\begin{proof}
Write
\[
  \beta=\Pbb(\Bin(q-2,p)=k-1),\qquad
  \gamma=\Pbb(\Bin(q-2,p)=k-2).
\]
The pivotal derivative identity gives the diagonal entries of the
Hessian as \(g_\tau'(z)R\).  Conditioning on a pair gives every
off-diagonal entry as \(g_\tau(z)^2(\gamma-\beta)\).
Since \(\sum_i v_i=0\),
\[
  D^2\mathcal S_{q,k,\tau}[v,v]
  =\bigl[g_\tau'(z)R-g_\tau(z)^2(\gamma-\beta)\bigr]
    \sum_i v_i^2.
\]
The elementary binomial ratios are
\[
  \frac\beta R=\frac{a}{1-p},\qquad
  \frac\gamma R=\frac b p.
\]
Using \(g_\tau'/g_\tau=m/z-1\) and \(a+b=1\), the coefficient
of \(\sum_i v_i^2\) becomes
\[
  g_\tau(z)R
  \left[\frac mz-1+\frac{a g_\tau(z)}{1-p}
                    -\frac{b g_\tau(z)}p\right]
  =\frac{g_\tau(z)R}{z}
    \bigl[a\eta_\tau(z)-b\zeta_\tau(z)\bigr],
\]
which proves~\eqref{eq:mds-barycenter-hessian}.

The barycenter is stationary by permutation symmetry.  The function
\[
  (q-k)\eta_\tau(z)-(k-1)\zeta_\tau(z)
\]
is strictly decreasing, has limit
\(m(q-k)-(k-1)\) at zero, and tends to \(-\infty\) at infinity.
Its sign gives the alternatives above.  A definite constrained
Hessian yields a strict local extremum on the positive face by the
second-order Taylor expansion.  A strict facewise local minimum
cannot be a global maximizer on the simplex.
\end{proof}

\begin{corollary}[The degenerate barycenter is a saddle]\label{cor:degenerate-saddle}
In case (ii) of Proposition~\ref{prop:mds-barycenter-stability}, at
\(M=qz_*\) the barycenter is neither a local minimum nor a local
maximum on its face.
\end{corollary}
\begin{proof}
Put \(z=z_*\), \(c=q-1\ge2\), \(x=z+h\), and \(y=z-h/c\).
For the objective \(G(h)\) along \((x,y,\ldots,y)\), the pivotal
calculation of Lemma~\ref{lem:one-small-critical-equation} gives
\(G'=-D_xK\) on both sides of zero, with \(D_x>0\) and
\(K=aP(x)/P(y)+bQ(x)/Q(y)-1\).
Write \(\langle f(L)\rangle=a f(\log P)+b f(\log Q)\).
At \(z\), \(\langle L'\rangle=(-a\eta+b\zeta)/z=0\), while
\(\langle L''\rangle=(-a\eta'+b\zeta')/z>0\).
Expanding \(\exp(L(x)-L(y))\) at \(h=0\) gives
\[
 K=\frac{h^2}{2}\left[(1-c^{-2})\langle L''\rangle
                +(1+c^{-1})^2\langle(L')^2\rangle\right]+O(h^3).
\]
The quadratic coefficient is strictly positive. Hence \(G'(h)<0\)
on both punctured sides of zero, giving larger and smaller values
arbitrarily close to the barycenter.
\end{proof}

Facewise local maximality alone does not compare different support sizes. The global comparisons among
the \(V_q(M)\) in Section~\ref{sec:mds-global-support} determine
optimality, while the Hessian also describes suboptimal barycenters.

\subsection{An obstruction to frozen-pair equalization}

The full stationarity conditions in the active-uniform proof cannot
be replaced by a rule that equalizes or collapses every unequal
pair while holding its shadow fixed.

\begin{example}[An unequal pair beats both equalization and collapse]
\label{ex:mds-frozen-pair}
Let \(F_2(x)=1-(1+x)e^{-x}\), and put
\[
  \alpha=\frac{9999}{10000},\qquad
  J(x)=F_2(x)+F_2(13-x)-\alpha F_2(x)F_2(13-x).
\]
Then
\begin{equation}\label{eq:mds-frozen-pair-signs}
  J(3)-J(0)>\frac{12}{10^6},\qquad
  J(3)-J(13/2)>\frac9{10^6}.
\end{equation}
Thus replacing \((3,10)\) by either \((0,13)\), \((13,0)\), or
\((13/2,13/2)\) decreases this frozen-pair objective.  The shadow
is realizable in an MDS problem: with \(q=3,k=2\), let the third
coordinate have recovery probability \(10000/10001\).  Its
pair-shadow parameter is exactly the displayed \(\alpha\).
\end{example}

\begin{proof}
Put \(E=e^{-1/2}\).  Direct substitution gives
\begin{align*}
  J(3)-J(0)
  &=\frac{1-4E^6-11E^{20}}{10000}
    +(14-44\alpha)E^{26},\\
  J(3)-J(13/2)
  &=\frac{-4E^6-11E^{20}+15E^{13}}{10000}
    +\frac{49\alpha}{4}E^{26}.
\end{align*}
Here is a rational certificate of both signs.  Set
\[
  L=\frac{6065306597126334}{10^{16}},\qquad
  U=\frac{6065306597126335}{10^{16}},\qquad
  S_j=\sum_{r=0}^j\frac{(-1/2)^r}{r!}.
\]
The alternating-series bounds and rational comparisons give
\(L<S_{21}<E<S_{20}<U\).  Since \(14-44\alpha<0\), substitution
of the appropriate endpoints in each signed term yields
\begin{align*}
  J(3)-J(0)
  &>\frac{1-4U^6-11U^{20}}{10000}
      +(14-44\alpha)U^{26}
    >\frac{12}{10^6},\\
  J(3)-J(13/2)
  &>\frac{-4U^6-11U^{20}+15L^{13}}{10000}
      +\frac{49\alpha}{4}L^{26}
    >\frac9{10^6}.
\end{align*}
All quantities in the last comparisons are rational.  Symmetry gives
\(J(13)=J(0)\).

For the asserted shadow, its two relevant masses are
\(\beta=10000/10001\) and \(\gamma=1/10001\), so
\(1-\gamma/\beta=\alpha\).  Because \(F_2\) is continuous and
strictly increasing from zero to one, this third-coordinate
probability is realized by a finite positive intensity.
\end{proof}

This example concerns a single conditional pair comparison.  It does
not require the fixed third coordinate to satisfy its own
stationarity equation.  The structured variations in
Section~\ref{sec:mds-success-modules} use those additional equations
to exclude asymmetric local maxima of the full objective.

\section{Global crossings and support phases}
\label{sec:mds-global-support}

Throughout this section, \(\tau>1\) and \(n\ge k\ge2\) are fixed.
For support-curve comparisons, we use the same formula for \(V_q\)
at every integer \(q\ge k\); feasible allocations still require
\(q\le n\).
Write \(c(q)=c_{k,\tau}(q)\), with \(q_0\) as in
\eqref{eq:mds-leading-coefficient}. We first classify every pair of
support curves and prove strict concavity in logarithmic support.
Together these yield Theorem~\ref{thm:mds-global-support-staircase}.
The support comparisons themselves do not use the active-uniform
theorem; that theorem supplies the final allocation classification.

\begin{theorem}[Complete pairwise crossing classification]
\label{thm:mds-pairwise-crossing}
Let \(\tau>1\) and let \(k,q,r\) be integers with
\(2\le k\le q<r\). Exactly one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item If \(c_{k,\tau}(r)\ge c_{k,\tau}(q)\), then
\(V_r(M)>V_q(M)\) for every \(M>0\). This includes equality of
the leading coefficients.
\item If \(c_{k,\tau}(r)<c_{k,\tau}(q)\), there is a unique
\(\beta_{q,r}>0\) at which \(V_q=V_r\), with
\[
 V_q(M)>V_r(M)\quad(0<M<\beta_{q,r}),\qquad
 V_q(M)<V_r(M)\quad(M>\beta_{q,r}).
\]
The crossing is transverse:
\(V_r'(\beta_{q,r})>V_q'(\beta_{q,r})>0\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Strict concavity in logarithmic support]
\label{thm:mds-log-support-concavity}
Let \(\tau>1\), \(k\ge2\) be an integer, and \(M>0\).
There is a positive continuous interpolation
\(\widetilde V(q,M)\) for real \(q\ge k\), agreeing with
\(V_q(M)\) at integers, such that
\[
 s\longmapsto\log\widetilde V(e^s,M),\qquad s\ge\log k,
\]
is strictly concave. In particular, for integers \(k\le q<r<t\),
\begin{equation}\label{eq:mds-geometric-support-interpolation}
 V_r(M)>V_q(M)^{1-\theta}V_t(M)^\theta,
 \qquad \theta=\frac{\log r-\log q}{\log t-\log q}.
\end{equation}
Among any finite set of consecutive feasible support sizes, at most
two maximize at a given budget, and if two do, they are adjacent.
\end{theorem}

\subsection{Cumulative-hazard geometry}

Put
\[
 S(x)=1-F_\tau(x),\qquad h(x)=\frac{g_\tau(x)}{S(x)},\qquad
 A(x)=-\log S(x)=\int_0^x h(t)\,dt.
\]
The cumulative hazard \(A\) increases strictly from zero to infinity.
Moreover \(h=1/P\), where \(P\) is the upper Gamma tail-to-density
ratio from Section~\ref{sec:mds-success-modules}. Thus
\(xh'(x)/h(x)=\eta_\tau(x)\), and
\eqref{eq:mds-gamma-eta-decrease} proves that this elasticity is
positive and strictly decreasing.

\begin{lemma}[Cumulative-hazard geometry]
\label{lem:mds-cumulative-hazard-geometry}
For \(\tau>1\), the function \(s\mapsto\log A(e^s)\) is strictly
concave. Its inverse \(s\mapsto\log A^{-1}(e^s)\) is strictly convex.
If \(T=A^{-1}\), then
\(e_T(y)=yT'(y)/T(y)\) is positive and strictly increasing.
\end{lemma}
\begin{proof}
For \(x>0\),
\begin{equation}\label{eq:mds-hazard-integrated-elasticity}
 \frac{A(x)}{xh(x)}=\int_0^1\frac{h(xv)}{h(x)}\,dv.
\end{equation}
For each \(0<v<1\),
\[
 \frac{d}{d\log x}\log\frac{h(xv)}{h(x)}
 =\eta_\tau(xv)-\eta_\tau(x)>0.
\]
Hence the integral in \eqref{eq:mds-hazard-integrated-elasticity} is
strictly increasing. Its reciprocal
\[
 \alpha(x)=\frac{xh(x)}{A(x)}
 =\frac{d}{d\log x}\log A(x)
\]
is positive and strictly decreasing, which proves strict concavity.
The increasing inverse is strictly convex, and more explicitly
\(e_T(y)=1/\alpha(T(y))\) is positive and strictly increasing.
\end{proof}

\subsection{An exponential comparison and its Gamma transfer}

\begin{lemma}[Density-ratio crossing lemma]
\label{lem:mds-density-ratio-crossing}
Let \(f,g\) be positive continuous probability densities on
\((0,\infty)\). If \(\log(g/f)\) is strictly concave, then
\[
 D(x)=\int_0^x(g(t)-f(t))\,dt
\]
has at most one zero in \((0,\infty)\). At such a zero,
\(D'(x)>0\), and the sign changes from negative to positive.
\end{lemma}
\begin{proof}
The set \(I=\{x:g(x)>f(x)\}=\{x:\log(g/f)>0\}\) is an interval,
because a superlevel set of a concave function is convex.  It is
nonempty: otherwise \(g\le f\) everywhere, and equality of the two
total integrals together with continuity would force \(g=f\),
contradicting strict concavity of \(\log(g/f)\).  The set cannot be the
entire half-line, again because the densities have equal integral.
Strict concavity also excludes an interval on which \(g/f=1\).
Consequently, on every nonempty region to the left of \(I\), the
integrand \(g-f\) is nonpositive and strictly negative on a set of
positive measure, so \(D<0\).  To the right of \(I\), total mass zero
gives
\[
 D(x)=-\int_x^\infty(g(t)-f(t))\,dt>0.
\]
On \(I\), \(D'=g-f>0\). Thus every zero lies in \(I\), is unique,
and has positive derivative. The same argument covers intervals
\(I\) with zero or infinity as an endpoint.
\end{proof}

\begin{lemma}[Exponential quantile-ratio monotonicity]
\label{lem:mds-exponential-quantile-ratio}
For integers \(2\le k\le q<r\), let \(X_q,X_r\) be the \(k\)-th
order statistics from \(q,r\) independent unit exponentials, with
quantiles \(Q_q,Q_r\). For \(0<u<1\),
\[
 Q_q(u)>Q_r(u),\qquad
 \frac{d}{du}\log\frac{Q_q(u)}{Q_r(u)}>0.
\]
\end{lemma}
\begin{proof}
Adding \(r-q\) independent observations strictly increases the
probability of at least \(k\) completions at every positive deadline,
which gives the first inequality. The density for sample size \(q\) is
\[
 f_q(x)=k\binom qk(1-e^{-x})^{k-1}e^{-(q-k+1)x}.
\]
For \(0<c<1\), set \(R_c(x)=c f_r(cx)/f_q(x)\). Then
\[
 (\log R_c)'(x)
 =(k-1)\left(\frac{c}{e^{cx}-1}-\frac1{e^x-1}\right)
 +(q-k+1)-c(r-k+1),
\]
and therefore
\[
 (\log R_c)''(x)=\frac{k-1}{x^2}[\Phi(x)-\Phi(cx)]<0,
 \qquad
 \Phi(x)=\left(\frac{x}{2\sinh(x/2)}\right)^2.
\]
Indeed, \(\Phi\) is strictly decreasing: for \(z>0\),
\(\sinh z-z\cosh z<0\), since its derivative is
\(-z\sinh z<0\) and its limit at zero is zero.

Fix \(u\), and put \(a=Q_q(u)\), \(b=Q_r(u)\),
\(c=b/a\in(0,1)\). At \(x=a\), the distribution functions
corresponding to \(c f_r(cx)\) and \(f_q(x)\) agree.
Lemma~\ref{lem:mds-density-ratio-crossing} gives
\(c f_r(b)>f_q(a)\), or \(b f_r(b)>a f_q(a)\). Thus
\[
 \frac{d}{du}\log\frac{a}{b}
 =\frac1{a f_q(a)}-\frac1{b f_r(b)}>0.
\]
\end{proof}

\begin{lemma}[Transfer through a geometrically convex function]
\label{lem:mds-quantile-transfer}
Suppose \(a(u)>b(u)>0\) are differentiable with positive derivatives
and \((\log a-\log b)'>0\). Let \(T:(0,\infty)\to(0,\infty)\)
be increasing and differentiable, with positive nondecreasing
elasticity \(e_T(y)=yT'(y)/T(y)\). Then
\[
 \frac{d}{du}\log\frac{T(a(u))}{T(b(u))}>0.
\]
\end{lemma}
\begin{proof}
Write \(A_1=(\log a)'\), \(B_1=(\log b)'\), so
\(A_1>B_1>0\). The derivative in question equals
\[
 e_T(a)A_1-e_T(b)B_1
 =e_T(a)(A_1-B_1)+(e_T(a)-e_T(b))B_1>0.
\]
\end{proof}

Let \(Y_{(k:q)}\) be the \(k\)-th order statistic of \(q\) unit-rate
Gamma variables of shape \(\tau\), and let \(K_q\) denote the
quantile function of \(qY_{(k:q)}\), whose distribution function is
\(V_q\). These variables have positive continuous densities on
\((0,\infty)\).

\begin{proposition}[Strict scaled Gamma quantile order]
\label{prop:mds-gamma-quantile-order}
For \(\tau>1\) and integers \(2\le k\le q<r\),
\begin{equation}\label{eq:mds-gamma-quantile-order}
 \frac{d}{du}\log\frac{K_q(u)}{K_r(u)}>0
 \qquad(0<u<1).
\end{equation}
\end{proposition}
\begin{proof}
The cumulative-hazard transform \(A(Y)\) is unit exponential.
Since \(A\) is increasing, \(Y_{(k:q)}\) has the distribution of
\(T(X_q)\), where \(T=A^{-1}\). Hence \(K_q(u)=qT(Q_q(u))\).
Apply Lemmas~\ref{lem:mds-cumulative-hazard-geometry},
\ref{lem:mds-exponential-quantile-ratio}, and
\ref{lem:mds-quantile-transfer}; the factor \(q/r\) does not affect
the logarithmic derivative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mds-pairwise-crossing}]
For a fixed pair \(q,r\), apply the endpoint estimates with a finite
support cap at least \(r\).  We use the elementary monotone-inversion
rules
\[
 H(x)\sim ax^p\ (x\downarrow0)
 \ \Longrightarrow\
 H^{-1}(u)\sim (u/a)^{1/p}\ (u\downarrow0),
\]
and
\[
 -\log(1-H(x))=ax+o(x)\ (x\to\infty)
 \ \Longrightarrow\
 H^{-1}(u)\sim a^{-1}\log\frac1{1-u}\ (u\uparrow1).
\]
Both follow by sandwiching the monotone function between the
corresponding comparison functions with factors \(1\pm\varepsilon\).
Proposition~\ref{prop:mds-small-depth} gives
\(V_q(M)\sim c(q)M^{\tau k}/\Gamma(\tau+1)^k\) at zero, so
\begin{equation}\label{eq:mds-quantile-zero}
 \lim_{u\downarrow0}\frac{K_q(u)}{K_r(u)}
 =\left(\frac{c(r)}{c(q)}\right)^{1/(\tau k)}.
\end{equation}
At infinity, Proposition~\ref{prop:mds-large-depth} yields
\[
 -\log(1-V_q(M))=\frac{q-k+1}{q}M+O(\log M),
 \qquad
 K_q(u)\sim\frac{q}{q-k+1}\log\frac1{1-u}.
\]
Consequently
\begin{equation}\label{eq:mds-quantile-one}
 \lim_{u\uparrow1}\frac{K_q(u)}{K_r(u)}
 =\frac{q(r-k+1)}{r(q-k+1)}>1,
\end{equation}
where the last inequality follows from \((r-q)(k-1)>0\).
All parameters in these asymptotics are fixed.

If \(c(r)\ge c(q)\), the limit in \eqref{eq:mds-quantile-zero}
is at least one. Strict increase of the quantile ratio implies
\(K_q(u)>K_r(u)\) for every \(0<u<1\), including when the limit
equals one. Equivalently, \(V_r(M)>V_q(M)\) for every \(M>0\).

If \(c(r)<c(q)\), the two endpoint limits lie on opposite sides
of one. The continuous strictly increasing ratio equals one at a
unique \(u_*\). Put \(\beta_{q,r}=K_q(u_*)=K_r(u_*)\).
Below \(u_*\), one has \(K_q<K_r\), and above it \(K_q>K_r\).
For a budget \(M\), set \(u=V_q(M)\), so \(K_q(u)=M\).
These quantile inequalities give the asserted signs of
\(V_r(M)-V_q(M)\). At equality,
\[
 0<\left.\frac{d}{du}\log\frac{K_q(u)}{K_r(u)}\right|_{u=u_*}
 =\frac1{\beta_{q,r}V_q'(\beta_{q,r})}
  -\frac1{\beta_{q,r}V_r'(\beta_{q,r})}.
\]
Positivity of the densities proves transversality.
\end{proof}

\subsection{Strict concavity in logarithmic support}

\begin{proof}[Proof of Theorem~\ref{thm:mds-log-support-concavity}]
Let \(E_0,\ldots,E_{k-1}\) be independent unit exponentials.
By memorylessness, the successive waiting times until the \(k\)-th
of \(q\) exponential clocks rings are independent with rates
\(q,q-1,\ldots,q-k+1\). Thus, for integer \(q\ge k\),
\[
 X_q\stackrel d=\sum_{j=0}^{k-1}\frac{E_j}{q-j}.
\]
The cumulative-hazard transform therefore gives
\begin{equation}\label{eq:mds-support-spacing}
 V_q(M)=\Pbb\left(
 \sum_{j=0}^{k-1}\frac{E_j}{1-j/q}\le qA(M/q)\right).
\end{equation}
Define \(\widetilde V(q,M)\) for real \(q\ge k\) by this same
right-hand side. It is positive and continuous: the coefficients
depend continuously on \(q\), every weighted exponential sum has
a continuous distribution, and dominated convergence applies.

Put \(s=\log q\) and \(U_j=\log E_j\). Their joint density is
\begin{equation}\label{eq:mds-logexp-density}
 \rho(u)=\exp\left(\sum_{j=0}^{k-1}(u_j-e^{u_j})\right),
 \qquad u\in\R^k,
\end{equation}
which is positive and log-concave. Set
\begin{align}
 L(u,s)&=\log\left(\sum_{j=0}^{k-1}
   \exp\{u_j-\log(1-je^{-s})\}\right),
   \label{eq:mds-joint-logsum}\\
 b_M(s)&=s+\log A(Me^{-s}).
   \label{eq:mds-log-support-boundary}
\end{align}
Then \(\widetilde V(e^s,M)=\mu(K_s)\), where \(\mu\) has density
\(\rho\) and \(K_s=\{u:L(u,s)\le b_M(s)\}\).
The function \(L\) is jointly convex: log-sum-exp is convex and
increasing in each argument, and
\[
 \frac{d^2}{ds^2}[-\log(1-je^{-s})]
 =\frac{je^{-s}}{(1-je^{-s})^2}\ge0.
\]
For each \(s\), the function \(u\mapsto L(u,s)\) is continuous and
convex, so \(K_s\) is a closed convex Borel set.  Lemma
\ref{lem:mds-cumulative-hazard-geometry} makes \(b_M\) strictly
concave.

Take \(s_0\ne s_1\), \(0<\theta<1\), and
\(s_\theta=(1-\theta)s_0+\theta s_1\). Put
\[
 \delta=b_M(s_\theta)-(1-\theta)b_M(s_0)-\theta b_M(s_1)>0.
\]
Joint convexity of \(L\) gives
\[
 (1-\theta)K_{s_0}+\theta K_{s_1}
 \subseteq
 K_\theta^-:=\{u:L(u,s_\theta)\le b_M(s_\theta)-\delta\}.
\]
The density \(\rho\) is log-concave, so Pr\'ekopa's theorem
\cite[Theorem~2]{Prekopa1973} makes the generated measure \(\mu\)
log-concave.  Applying its defining Minkowski inequality to the closed
convex Borel sets above yields
\[
 \mu(K_\theta^-)
 \ge\mu(K_{s_0})^{1-\theta}\mu(K_{s_1})^\theta.
\]
The shell
\[
 \{u:b_M(s_\theta)-\delta<L(u,s_\theta)<b_M(s_\theta)\}
\]
is nonempty and open, since
\(L(u+t(1,\ldots,1),s)=L(u,s)+t\). Its measure is positive
because \(\rho>0\) everywhere. Hence
\[
 \widetilde V(e^{s_\theta},M)>
 \widetilde V(e^{s_0},M)^{1-\theta}
 \widetilde V(e^{s_1},M)^\theta.
\]
No equality classification for Pr\'ekopa--Leindler is needed.
Restricting to integers proves
\eqref{eq:mds-geometric-support-interpolation}. Two nonadjacent
maximizers would force an intermediate integer support to have
strictly larger value, which is impossible.
\end{proof}

\begin{remark}[Beta form of the interpolation]
\label{rem:mds-beta-interpolation}
The interpolation is \(\widetilde V(q,M)=I_{F_\tau(M/q)}(k,q-k+1)\),
where \(I_p(a,b)\) is the distribution function of a
\(\mathrm{Beta}(a,b)\) variable at \(p\). Indeed, for
\(Z=\sum_{j=0}^{k-1}E_j/(q-j)\),
\[
 \E e^{-\sigma Z}
 =\prod_{j=0}^{k-1}\frac{q-j}{q-j+\sigma}
 =\frac{\Gamma(q+1)\Gamma(q-k+1+\sigma)}
        {\Gamma(q-k+1)\Gamma(q+1+\sigma)}.
\]
For nonnegative integer \(\sigma\), these are the moments of a
\(\mathrm{Beta}(q-k+1,k)\) variable. Uniqueness of moments on
\([0,1]\) identifies \(e^{-Z}\) with that law. Applying the symmetry
of the beta distribution to \(\Pbb(Z\le A(M/q))\) gives the formula.
This closed form is not required for the concavity proof.
\end{remark}

\subsection{Ordered transitions and the allocation phases}

\begin{lemma}[An adjacent tie is a global tie]
\label{lem:mds-adjacent-global-tie}
Let \(\tau>1\), \(n\ge k\ge2\), and \(k\le q<n\).
If \(V_q(M)=V_{q+1}(M)\) at \(M>0\), then
\[
 V_r(M)<V_q(M)
 \qquad(r\in\{k,\ldots,n\}\setminus\{q,q+1\}).
\]
\end{lemma}
\begin{proof}
Let \(f(s)=\log\widetilde V(e^s,M)\). Its secant slope between
\(\log q\) and \(\log(q+1)\) is zero. Strict concavity makes every
secant continuing to the right have negative slope, and every
secant ending at \(\log q\) from the left have positive slope.
Thus every value outside the adjacent pair is strictly smaller.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mds-global-support-staircase}]
The leading coefficients have a strictly concave logarithmic
interpolation: using \(\binom{x}{k}=k!^{-1}\prod_{j=0}^{k-1}(x-j)\),
\[
 \frac{d^2}{ds^2}\log c(e^s)
 =-\sum_{j=1}^{k-1}\frac{je^s}{(e^s-j)^2}<0
 \qquad(s\ge\log k).
\]
Their integer values are strictly unimodal, apart from a possible
tie at two adjacent maximizing integers. Since \(q_0\) is the larger
maximizer, \(c(q)>c(q+1)\) for \(q_0\le q<n\).
Theorem~\ref{thm:mds-pairwise-crossing} supplies each unique adjacent
crossing \(\beta_q=\beta_{q,q+1}>0\).

At \(M=\beta_q\), Lemma~\ref{lem:mds-adjacent-global-tie} gives
\(V_{q+2}(M)<V_{q+1}(M)\) whenever \(q+2\le n\).
The crossing of \(q+1,q+2\) must occur later, so
\(\beta_q<\beta_{q+1}\).
For \(k\le r<q_0\), one has \(c(q_0)\ge c(r)\), and
Theorem~\ref{thm:mds-pairwise-crossing} gives
\(V_{q_0}(M)>V_r(M)\) for every positive budget. Such supports
are permanently dominated.

If \(\beta_{q-1}<M<\beta_q\), each adjacent crossing below \(q\)
has occurred and each crossing at or above \(q\) has yet to occur.
Chaining their strict comparisons makes \(q\) the unique maximizing
support. At \(M=\beta_q\), Lemma~\ref{lem:mds-adjacent-global-tie}
gives exactly the two maximizing supports \(q,q+1\).
If \(q_0=n\), all smaller supports are permanently dominated and
there are no crossings to list. Finally,
Theorem~\ref{thm:gamma-active-uniform} gives exactly the stated
maximizing allocations, including all equality cases at a boundary.
\end{proof}

\begin{corollary}[Nonadjacent crossing locations]
\label{cor:mds-nonadjacent-crossing-location}
Let \(\tau>1\), \(n\ge k\ge2\), and
\(q_0\le q<r-1\le n-1\). Then
\[
 \beta_q<\beta_{q,r}<\beta_{r-1}.
\]
At \(V_q(\beta_{q,r})=V_r(\beta_{q,r})\), every integer support
strictly between \(q\) and \(r\) has larger value. This equality is
therefore not a global tie.
\end{corollary}
\begin{proof}
At \(\beta_q\), support \(r\) is below \(q\); at
\(\beta_{r-1}\), support \(q\) is below \(r\).
The unique crossing lies between these budgets.
Theorem~\ref{thm:mds-log-support-concavity} gives the last assertion.
\end{proof}

For \(k=10,\tau=2,n\ge12\),
Example~\ref{ex:mds-small-depth-twelve} and the staircase theorem give
the sequence \(12,13,\ldots,n\), with every listed support optimal
on a nonempty open interval. Supports \(10,11\) never become optimal.
This illustrates why absence of skipped transitions refers to the
phases beginning at \(q_0\), rather than asserting that \(q_0=k\).
For \(n=16\), the four transition budgets are approximately
\[
\begin{array}{c@{\qquad}r}
\text{Transition}&\text{Budget}\\[2pt]
12\longrightarrow13&3.751806808726\\
13\longrightarrow14&8.851172168188\\
14\longrightarrow15&14.333018261348\\
15\longrightarrow16&20.197931039196
\end{array}
\]
These diagnostic values were computed with 80-decimal working
precision; the displayed decimals are approximations. The
\href{https://github.com/long-mathematics/mds-coverage-optimization/blob/d753dc8d8765a4404b10256209e771e32b83ddd4/scripts/verify_support_phases.py}{repository support-phase diagnostic}
records finite numerical checks. Existence, uniqueness, and ordering
of the transitions follow from the analytic proof above.
The cases \(k=1\), \(\tau\le1\), and \(k=n\) retain the
classifications in Theorem~\ref{thm:gamma-active-uniform}.

\subsection{The size of the late support transitions}

\begin{theorem}[Large-support transition budget]\label{thm:late-crossing}
Fix \(k\ge2\) and \(\tau>1\). Write \(d=k-1\), \(a=\tau-1\).
For all sufficiently large integers \(q\), the crossing \(\beta_q\)
exists in every simplex with \(n\ge q+1\), and
\[
 \frac{\beta_q}{q(q+1)}
 =\frac{a}{d}\left(\log q+\log\log q+\log\frac{a}{d}-1\right)
   -\frac{\log\Gamma(\tau)}{d}+o(1)
 \qquad(q\to\infty).
\]
\end{theorem}
\begin{proof}
The leading coefficient is eventually strictly decreasing by
Proposition~\ref{prop:mds-leading-localization}; its maximizer stays
bounded as the cap grows. Thus the staircase theorem gives the claimed
crossing and its orientation. Set \(M=q(q+1)w\), \(z=(q+1)w\),
\(z'=qw\), and \(u(x)=1-F_\tau(x)\). We work uniformly for
\(c\log q\le w\le C\log q\), with fixed \(0<c<C\).
For \(s=q,q+1\) set \(x=M/s\). Failure allows at most \(d\) successes.
In its binomial sum the term for \(d\) successes dominates: each ratio
of a preceding term to the next is at most
\(d\,u(x)/[(s-d+1)(1-u(x))]\). In particular,
\[
 \log(1-V_s(M))=\log\binom{s}{d}+(s-d)\log u(x)+O_d(u(x)).
\]
The upper-tail integral in \eqref{eq:mds-gamma-P-integral} gives
\(\log u(x)=-x+a\log x-\log\Gamma(\tau)+O_\tau(1/x)\).
Even after multiplication by \(s-d\), the error is \(O(1/w)=o(1)\).
Subtracting the formula for \(q\) from that for \(q+1\) gives
\[
 \log\frac{1-V_{q+1}(M)}{1-V_q(M)}
 =-dw+a\log((q+1)w)-a-\log\Gamma(\tau)+o(1).
\]
Indeed the binomial-coefficient ratio tends to one, and
\((q+1-d)\log(q/(q+1))=-1+o(1)\).
At \(w=c\log q\) the leading term is \((a-dc)\log q\).
Taking constants on either side of \(a/d\) brackets the unique zero
and gives \(w_q=\beta_q/[q(q+1)]\sim(a/d)\log q\).
Substituting \(\log w_q=\log\log q+\log(a/d)+o(1)\) at that zero
proves the expansion.
\end{proof}

\subsection{Fixed reads at the first feasible deadline}
\begin{corollary}[First feasible fixed-read budget]\label{cor:first-fixed-budget}
For integer \(t\ge2\) and \(n\ge k\ge1\), let exactly \(kt\) independent
reads have common sampling law \(p\). The maximum probability of recovering
at least \(k\) types with \(t\) copies apiece is
\[
 \frac{(kt)!}{(t!)^k}\max_{k\le q\le n}\frac{\binom qk}{q^{kt}} .
\]
Each uniform law on a support attaining the displayed maximum is optimal.
\end{corollary}
\begin{proof}
Success at \(kt\) reads requires exactly \(t\) copies of each of \(k\)
types. Its probability is \((kt)!/(t!)^k\) times
\(E(p)=\sum_{|I|=k}\prod_{i\in I}p_i^t\).
For fixed \(p\), conditioning the Poissonized experiment on its total
count shows that \(M^{-kt}\mathcal S_{n,k,t}(Mp)\to E(p)/(t!)^k\)
as \(M\downarrow0\): counts less than \(kt\) contribute zero and the
Poisson mass above \(kt\) is \(O(M^{kt+1})\).
Theorem~\ref{thm:full-mds-active-uniform} bounds this expression by the
maximum over finitely many uniform-support laws. Passing to the limit in
that finite maximum gives the asserted bound, attained by substitution.
\end{proof}
For \(k,t\ge2\), this particular extremal problem also occurs in graph
inducibility. Sample \(kt\) independent part labels with law \(p\) and
join two vertices exactly when their labels differ. The induced graph is
the complete \(k\)-partite graph with \(t\) vertices in every part exactly
on the success event above. The finite-part optimization is covered by
Liu, Ma and Zhu~\cite[Theorem~3.1]{LiuMaZhu2026}; see also
Yuster~\cite[arXiv v1, Theorem~1.6]{Yuster2026} for earlier cases. The limit argument explains
how this known extremum enters the Gamma staircase. For later read
counts several occupancy patterns can contribute.

\begin{remark}[Support comparisons for other common responses]
\label{rem:mds-common-response-support}
Let \(F\) be a continuously differentiable distribution function on
\((0,\infty)\), with positive density, \(F(0)=0\), and
\(\lim_{x\to\infty}F(x)=1\). Suppose that its cumulative hazard
\(A=-\log(1-F)\) satisfies strict concavity of
\(s\mapsto\log A(e^s)\). The spacing and Pr\'ekopa argument then
gives strict concavity in logarithmic support for the curves
\(\Pbb(\Bin(q,F(M/q))\ge k)\). For \(k\ge2\), the inverse-hazard
comparison also gives strict quantile-ratio ordering. Any pair thus
has at most one crossing, with the same transverse orientation in
favor of the larger support. The Gamma endpoint asymptotics above
are what decide crossing existence and identify \(q_0\) and the
terminal support in the present theorem. This remark concerns
active-uniform candidates only: a global allocation theorem for a
different response requires a separate argument, such as the criterion
in Section~\ref{subsec:common-recovery-criterion}.
\end{remark}

\section{A sufficient criterion for a common recovery response}
\label{subsec:common-recovery-criterion}

The active-uniform proof uses a specific set of properties of the common
recovery curve. We now state these properties as a sufficient criterion.
The cardinality recovery rule and the unweighted budget are retained.

\begin{proposition}[A common-response tail-ratio criterion]
\label{prop:common-recovery-active-uniform}
Let \(F\) be an absolutely continuous distribution function on
\([0,\infty)\), with \(F(0)=0\) and \(\lim_{x\to\infty}F(x)=1\).
Suppose its density \(g\) is positive and \(C^2\) on
\((0,\infty)\), and satisfies
\begin{equation}\label{eq:common-response-density-hypotheses}
  g(0+)=0,\qquad \lim_{x\to\infty}g(x)=0,
  \qquad (\log g)''(x)<0\quad(x>0).
\end{equation}
Define
\[
  P(x)=\frac{1-F(x)}{g(x)},\qquad
  Q(x)=\frac{F(x)}{g(x)}.
\]
Assume that on \((0,\infty)\),
\begin{equation}\label{eq:common-response-slope-hypotheses}
  L_1(x)=\frac{-P'(x)}{Q'(x)}
       \quad\hbox{is strictly decreasing},\qquad
  L_2(x)=\frac{(-P'(x))Q(x)^2}{Q'(x)P(x)^2}
       \quad\hbox{is strictly increasing}.
\end{equation}
For independent \(B_i\sim\Bernoulli(F(\lambda_i))\), every global
maximizer of
\[
  \mathcal S_F(\lambda)
  =\Pbb\left(\sum_{i=1}^n B_i\ge k\right),
  \qquad \lambda_i\ge0,\quad\sum_i\lambda_i=M,
\]
is uniform on its positive support, for every \(n\ge1\),
\(1\le k\le n\), and \(M>0\).  In particular,
\begin{equation}\label{eq:common-response-active-uniform-value}
  \max_{\lambda_i\ge0,\ \sum_i\lambda_i=M}\mathcal S_F(\lambda)
  =\max_{q=k,\ldots,n}
      \Pbb\bigl(\Bin(q,F(M/q))\ge k\bigr).
\end{equation}
The full set of maximizers consists of the permutations of the
active-uniform allocations whose support sizes attain this finite
maximum.  If \(k=1\), their support size is one; if \(k=n\), the
unique maximizer is full uniformity.
\end{proposition}

\begin{proof}
We establish the properties of the response that are needed by the
pair-shadow argument, and then exclude the possible asymmetric
stationary patterns.

\medskip\noindent\emph{Tail ratios and endpoint faces.}
Put \(u=(\log g)'\), so \(u'<0\).  Differentiation gives
\begin{equation}\label{eq:common-response-tail-odes}
  P'=-1-uP,\qquad Q'=1-uQ.
\end{equation}
In fact \(P'<0\) and \(Q'>0\).  To see the first assertion, it is
immediate from~\eqref{eq:common-response-tail-odes} when \(u(x)\ge0\).
If \(u(x)<0\), strict log-concavity gives
\[
  \frac{g(x+s)}{g(x)}<e^{u(x)s}\quad(s>0),
  \qquad
  P(x)=\int_0^\infty\frac{g(x+s)}{g(x)}\,ds<\frac{-1}{u(x)}.
\]
Again \(P'(x)<0\).  For \(Q'\), the case \(u(x)\le0\) is
immediate.  If \(u(x)>0\), the corresponding tangent-line bound
to the left gives
\[
  Q(x)=\int_0^x\frac{g(s)}{g(x)}\,ds
       <\int_0^x e^{u(x)(s-x)}\,ds<\frac1{u(x)},
\]
so \(Q'(x)>0\).  Thus the quotients in
\eqref{eq:common-response-slope-hypotheses} are well defined.

The hazard \(g/(1-F)=1/P\) is strictly increasing, while
\((\log F)'=g/F=1/Q\) is strictly decreasing.  The latter property
and strict Jensen show that on a positive \(q\)-face the
all-must-succeed objective \(\prod_iF(\lambda_i)\) is uniquely
maximized at its barycenter.  For \(k=1\), let
\(A(x)=-\log(1-F(x))\).  Since \(A(0)=0\) and \(A'\) is strictly
increasing,
\[
  A(x+y)>A(x)+A(y)\quad(x,y>0).
\]
Merging any two positive coordinates therefore strictly increases
the at-least-one-success probability.  This proves the stated
\(k=1\) conclusion.

\medskip\noindent\emph{Marginal-ratio shape.}
For \(\alpha<1\), define
\[
  D_\alpha=1-\alpha F>0,
  \qquad L_\alpha=\frac g{D_\alpha},
  \qquad N_\alpha=uD_\alpha+\alpha g.
\]
Then
\[
  L_\alpha'=\frac g{D_\alpha^2}N_\alpha,
  \qquad N_\alpha'=u'D_\alpha<0.
\]
The density assumptions imply
\(L_\alpha(0+)=L_\alpha(\infty)=0\).  Because \(L_\alpha\) is
positive in the interior, it has an interior maximum.  The strict
decrease of \(N_\alpha\) makes this maximum unique; denote its
location by \(x_*(\alpha)\).  At the critical point,
\[
  \partial_\alpha N_\alpha=g-uF=\frac g{D_\alpha}>0.
\]
The implicit-function theorem consequently shows that
\(x_*(\alpha)\) is strictly increasing in \(\alpha\).

\medskip\noindent\emph{Stationary-pattern exclusion.}
The differentiation and conditioning in Lemmas
\ref{lem:support-shadow-kkt-general} and \ref{lem:pair-shadow-reduction}
use only \(F'=g>0\), \(0<F<1\), and independence. They therefore hold
for the present response without modification. Lemma
\ref{lem:pair-shadow-monotonicity} concerns only Bernoulli convolutions.
Together with the marginal-ratio shape just proved, these statements
supply precisely the hypotheses used in Propositions
\ref{prop:no-three-active-levels} and \ref{prop:two-level-one-small}:
three distinct active levels are impossible, and splitting two equal
small coordinates gives positive second variation. Thus a nonuniform
interior local maximum could only have the form \((x,y,\ldots,y)\),
where \(0<x<y\).

The binomial coefficient calculation in Lemma
\ref{lem:one-small-critical-equation} also uses no Gamma identity.
Writing \(a=(q-k)/(q-1)\), \(b=(k-1)/(q-1)\), it gives
\[
 \frac{D_y}{D_x}=1+K(x,y),\qquad
 K(x,y)=a\frac{P(x)}{P(y)}+b\frac{Q(x)}{Q(y)}-1.
\]
At stationarity, put \(S=(P(x)-P(y))/(Q(y)-Q(x))\). Then
\(b/a=S Q(y)/P(y)\). Cauchy's mean-value theorem and the two
slope assumptions give
\[
 S<L_1(x),\qquad
 S\frac{Q(x)Q(y)}{P(x)P(y)}<L_2(y).
\]
Consequently
\[
 K_x=\frac{aQ'(x)}{P(y)}[S-L_1(x)]<0,
 \qquad
 K_y=a\frac{P(x)(-P'(y))}{P(y)^2}
       -b\frac{Q(x)Q'(y)}{Q(y)^2}>0.
\]
Along \(y=(M-x)/(q-1)\), the objective \(G\) satisfies
\(G'=-D_xK\). At a stationary point,
\[
 G''=-D_x\left(K_x-\frac{K_y}{q-1}\right)>0.
\]
This is the same feasible-direction exclusion as in
Proposition~\ref{prop:no-one-small-local-max}; it rules out the final
asymmetric pattern.

Finally, compactness gives a global maximizer.  Its positive support
has size \(q\ge k\), because smaller supports have zero success
probability while a \(k\)-point uniform allocation has positive
success probability.  It is an interior local maximum on its
positive face.  The endpoint cases and the preceding exclusions
force that face's barycenter.  Evaluation on each possible support
gives~\eqref{eq:common-response-active-uniform-value} and the complete
equality description.
\end{proof}

The Gamma responses \(F_\tau\), \(\tau>1\), satisfy all these
hypotheses by the tail-ratio inequalities proved in
Section~\ref{sec:mds-success-modules}.  Strict log-concavity of the
density supplies the marginal-ratio and level reductions; the two
slope conditions in~\eqref{eq:common-response-slope-hypotheses}
supply the final exclusion.  The criterion applies to a common
response under an unweighted total budget.  It makes no optimizer
claim for unequal response curves, unequal allocation costs, or a
general upward-closed recovery family.

\section{Perturbation bounds and finite support comparisons}\label{sec:perturbation}

A coordinatewise uniform coupling gives a two-sided perturbation estimate.  It
controls the effect of an approximate allocation or an approximate
recovery curve without a new optimization argument.

\begin{proposition}[Perturbation bound]
\label{prop:recovery-perturbation}
Let \(B_i\sim\Bernoulli(a_i)\) and
\(\widetilde B_i\sim\Bernoulli(\widetilde a_i)\) be independent
within each family, with \(a_i,\widetilde a_i\in[0,1]\).  For
every event \(\mathcal A\subseteq\{0,1\}^n\),
\[
 \bigl|\Pbb(B\in\mathcal A)
       -\Pbb(\widetilde B\in\mathcal A)\bigr|
 \le \min\left\{1,\sum_{i=1}^n|a_i-\widetilde a_i|\right\}.
\]
Consequently, for any common recovery curve \(F\),
\[
 \bigl|\mathcal S_F(\lambda)-\mathcal S_F(\widetilde\lambda)\bigr|
 \le \sum_i|F(\lambda_i)-F(\widetilde\lambda_i)|,
 \qquad
 \mathcal S_F(\lambda)
 :=\Pbb\!\left(\sum_i\Bernoulli(F(\lambda_i))\ge k\right),
\]
where the Bernoulli variables are independent.  If \(F\) is
\(L\)-Lipschitz, the right-hand side is at most
\(L\|\lambda-\widetilde\lambda\|_1\).  For the Gamma curve
\(F_\tau\) with \(\tau\ge1\), one can take
\[
 L_\tau=
 \begin{cases}
  1,&\tau=1,\\[2pt]
  (\tau-1)^{\tau-1}e^{-(\tau-1)}/\Gamma(\tau),&\tau>1.
 \end{cases}
\]
\end{proposition}

\begin{proof}
Take independent uniform \(U_i\) and set
\(B_i=\1_{\{U_i\le a_i\}}\),
\(\widetilde B_i=\1_{\{U_i\le\widetilde a_i\}}\).
The two event indicators agree unless at least one coordinate
differs.  The union bound gives the first inequality, and the
remaining estimates follow by substitution and the Lipschitz
property.  For \(\tau>1\), differentiating the Gamma density
shows that its maximum occurs at \(\tau-1\); at \(\tau=1\),
the density is \(e^{-x}\).
\end{proof}

\begin{remark}[A certified finite comparison]
Suppose one of the active-uniform candidates has value exceeding
every other candidate by a positive gap \(\delta\).  If every
candidate allocation is perturbed by at most \(\varepsilon\) in
\(\ell^1\), the winning candidate remains strictly best among
these perturbed candidates whenever
\(2L_\tau\varepsilon<\delta\).  The same conclusion holds for
any candidate values known within a common error bound smaller
than \(\delta/2\).  This is a gap between finitely many support
comparisons; continuity prevents a positive objective gap from
all nonuniform allocations arbitrarily close to a maximizer.
For \(0<\tau<1\), the density is unbounded at zero, but the
CDF perturbation bound in Proposition
\ref{prop:recovery-perturbation} still applies.
\end{remark}

\section{Further questions and verification scope}
Theorems~\ref{thm:mds-pairwise-crossing},
\ref{thm:mds-log-support-concavity}, and
\ref{thm:mds-global-support-staircase} settle the global support
comparisons: crossings are unique whenever they exist, support
re-entry is impossible, and the optimizing support visits every
integer from \(q_0\) through \(n\). Quantitative questions remain,
including finite error bounds for the transition budgets \(\beta_q\), their
dependence on \(k,\tau\), and asymptotic descriptions when the
parameters grow together. Theorem~\ref{thm:late-crossing} handles growing support at fixed \(k,\tau\). The fixed-parameter endpoint expansions in
Section~\ref{sec:mds-support} do not assert uniformity in such regimes.

Further directions are to identify common responses satisfying
Proposition~\ref{prop:common-recovery-active-uniform}, sharpen the mixed
Gamma bound, and determine what replaces equal-positive-coordinate
extremizers for heterogeneous responses or unequal costs. For integer
thresholds \(t\ge2\), exact fixed-read optimization concerns coupled
multinomial counts; a Poissonization sandwich transfers probability
bounds, not coefficientwise optimizer classifications. Likewise,
optimizing at each deadline does not justify interchanging optimization
with integration to minimize expected completion time. When one law wins at every deadline (for example, full uniformity when \(q_0=n\)), integrating its survival function gives a mean-time minimizer. When \(q_0<n\) and \(k\ge2,\tau>1\), the disjoint unique support sizes on different open phases exclude a single law attaining all deadline optima. The minimizing fixed law for the mean in that regime remains to be determined.

The repository includes exact finite checks, symbolic identity checks,
and explicitly labeled numerical diagnostics. They supplement the
analytic proofs above and do not certify their infinite parameter
ranges. The global support proof uses decreasing Gamma hazard
elasticity, an elementary exponential quantile comparison, and the
classical Pr\'ekopa--Leindler inequality; its allocation conclusion
additionally uses the active-uniform theorem. It does not require
unimodality of a ratio of Gamma completion densities, the local
barycenter Hessian, or the expected-terminal-cloud staircase.
No proof-assistant formalization is claimed. Stable statement labels
and a dependency ledger are supplied to support subsequent independent
auditing and formalization.

\end{document}